\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,hmargin=1.08in,top=.97in,bottom=1in,headsep=.2in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{libertine}
\usepackage[libertine]{newtxmath}
\usepackage{microtype,booktabs,xcolor,enumitem}

\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
 pdfauthor={Josh Winters},pdftitle={Stable communities with unknown feeding strengths}]{hyperref}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\allowdisplaybreaks[2]
\begin{document}
\title[Stable communities with unknown feeding strengths]{Stable communities with unknown feeding strengths}
\author{Deposited by Josh Winters}
\date{31 December 2026}
\begin{abstract}
Suppose the feeding links in a community are known but their strengths
are not. Strengths have no prescribed upper bound and may approach zero.
Fix all nonzero intrinsic growth rates, positive self-limitation
coefficients and positive conversion ratios. In a diagonally stable
Lotka--Volterra model an exact graph test determines which sets can
remain at equilibrium from positive initial conditions. Residents
must have a food path inside the set to a species of positive intrinsic
growth. Each missing species of positive intrinsic growth must have
a resident predator. Both conditions together suffice even for strict
resistance to invasion. We derive the complete range of attainable
richness, an exact cut formula for guaranteeing a species' presence
across interaction strengths, and a realization of each adjacent pair
of attainable supports by varying a single link. The minimum richness
problem is NP-complete in decision form even with only two trophic levels.
\end{abstract}
\maketitle

\section{Growth signs and survival}

The removal of a resource may interrupt every route by which a
consumer obtains energy. This observation underlies the use of
dominators to study secondary extinction \cite{AB}. There is a
second requirement if all species in a pool start present. A
resource capable of growth on its own can survive unless enough
of its consumers remain. We show how these two requirements fit
together in a class with a globally attracting equilibrium.

We allow arbitrary finite directed feeding maps without self-links.
Write $i\to j$ if $i$ eats $j$. For this link fix an efficiency
$e_{ij}>0$ and allow its strength $a_{ij}>0$ to vary. Its two
contributions to per capita rates are $+e_{ij}a_{ij}x_j$ at $i$
and $-a_{ij}x_i$ at $j$. Both directions between a pair are allowed,
with contributions added. The equations are
\begin{equation}\label{model}
 \dot x_i=x_i r_i(x),\qquad
 r_i(x)=b_i-d_i x_i+\sum_{i\to j} e_{ij} a_{ij} x_j
                          -\sum_{k\to i} a_{ki}x_k .
\end{equation}
Fix $d_i>0$ and $b_i\ne0$ at every vertex. Write
$P=\{i:b_i>0\}$. In a common special case $P$ consists of the
basal species, with all consumers depending on prey. In general a
species in $P$ may feed within the map and have outside resources.
Growth signs stay fixed even when considering deletions of links.
The exclusion of zero intrinsic rates matters. An absent species
with $b_i=0$, a resident prey and no resident predator has positive
rate, which the two conditions below would miss.

Write $r=b-Mx$. Vary the strengths over all positive assignments
for which there is a positive diagonal $H$ with
$HM+M^\top H$ positive definite. This is the diagonal stability
hypothesis. It holds at sufficiently small strengths, and at all
strengths on an oriented forest by scaling the two effects on each
edge to equal magnitudes. By an oriented forest we mean an
undirected forest with a single direction per edge, excluding
reciprocal pairs. The hypothesis supplies a common stability
criterion across supports. We use positive self-limitation also at
consumers. Assembly rules derived for undamped consumers, such as
the trophic level constraints in \cite{HMS}, address a different
matrix class.

A state $x\ge0$ is saturated if $r_i(x)=0$ wherever $x_i>0$ and
$r_i(x)\le0$ elsewhere. It is strictly saturated if all the latter
inequalities are strict. A set $S$ is attainable if it is the
support of a saturated state for some admissible strengths. The
coefficients $b,d,e$ are the same across choices of $S$.

\begin{theorem}\label{attain}
A set $S$ is attainable if and only if both of the following hold.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.3em]
\item Every vertex of $S$ can reach $P\cap S$ by a directed path
in $S$, possibly of length zero.
\item For every $j\in P\setminus S$ there is an $i\in S$ with
$i\to j$.
\end{enumerate}
Every attainable set admits a strictly saturated realization on an
open set of strengths. At each admissible assignment the saturated
state is unique and attracts every trajectory with all species
initially positive.
\end{theorem}

In particular attainability depends on the signs of the intrinsic
rates alone once the feeding map is given. This is a statement about
the range across link strengths. It does not identify the state at
any specified assignment of those strengths.

\section{Proof of the support criterion}

For efficiencies at most one, the support test also follows from
the zero targets in the companion biomass criterion \cite{Q}.
Here we allow arbitrary positive efficiencies and develop the
richness, switching, cut and complexity results directly.

We recall the stability argument \cite{Goh,TA} to include boundary equilibria.
For sufficiently small $\delta>0$ the mapping
\[
 z\longmapsto [z+\delta H(b-Mz)]_+
\]
is a contraction in Euclidean norm. Indeed for any unit vector
$v$, the square norm of $(I-\delta HM)v$ is
$1-\delta v^\top(HM+M^\top H)v+\delta^2\|HMv\|^2$,
uniformly less than one for small $\delta$. Coordinatewise clipping
does not increase distances. Its fixed point $x^*$ is the unique
saturated state.

On the positive orthant use the function
\[
 V(x)=\sum_i H_{ii}
 \bigl(x_i-x_i^*-x_i^*\log(x_i/x_i^*)\bigr)
\]
with summand $H_{ii}x_i$ at a missing species. With
$z=x-x^*$ we have
\[
 \dot V=z^\top H r(x^*)-z^\top HMz\le-\lambda\|z\|^2
\]
for some $\lambda>0$. Indeed each nonzero term in the first
product is nonpositive. The sublevel sets bound all coordinates
above and resident coordinates away from zero. Positive solutions
therefore continue for all positive time. The squared distance is
integrable with bounded derivative, so tends to zero. This is the
global stability property used below.

\begin{proof}[Necessity in Theorem~\ref{attain}]
Let $W\subseteq S$ be the vertices without a path in $S$ to $P\cap S$.
They have negative intrinsic growth and receive no food from
$S\setminus W$. Predation from outside $W$ can only lower their
rates. If $W$ were nonempty, multiplying their balances by
$H_{ii} x_i$ and summing would give
\[
 0\le x_W^\top H_{WW} b_W -
 x_W^\top H_{WW}M_{WW}x_W<0.
\]
This proves \textup{(i)}. A missing member of $P$ without a resident
predator would have strictly positive rate. This gives \textup{(ii)}.
\end{proof}

\begin{proof}[Sufficiency in Theorem~\ref{attain}]
Temporarily give unused links strength zero. For each $i\in S\setminus P$
choose a single prey $p(i)$ one step closer to $P\cap S$ on a shortest
directed path. This gives a forest of arrows ending at positive-growth
roots. To see that no undirected cycle remains, each nonroot has one
outgoing link, so any undirected cycle would force a directed cycle.
For each $j\in P\setminus S$ additionally choose one resident predator
and attach $j$ as its leaf. The remaining missing species are isolated.

On each link from $i$ to its parent define the positive flux
$F_i=a_{i,p(i)}x_i x_{p(i)}$. Give every nonroot resident a common
small abundance $\varepsilon>0$. Starting at the leaves and proceeding
towards the roots, prescribe
\begin{equation}\label{flow}
 F_i=\frac{\varepsilon(d_i\varepsilon-b_i)+
                  \sum_{k:p(k)=i}F_k}{e_{i,p(i)}}.
\end{equation}
These positive fluxes tend to zero with $\varepsilon$.
For a root $j$ solve
\[
 x_j(b_j-d_jx_j)=\sum_{k:p(k)=j} F_k .
\]
The maximum on the left is $b_j^2/(4d_j)>0$. For sufficiently small
$\varepsilon$ a positive solution exists at every root. Take the
larger solution, also when the sum is zero. The prescribed fluxes now
give finite positive strengths on the resident forest. Equation
\eqref{flow} is precisely the nonroot balance multiplied by abundance.

Each missing positive-growth leaf $j$ can be suppressed strictly
by taking the strength from its chosen predator $i$ larger than
$b_j/x_i$. These links make no contribution to the resident
balances. The isolated missing species have strictly negative rates.
The active links form an oriented forest. Set $H_{jj}=e_{ij}H_{ii}$
on each active edge $i\to j$, choosing one positive starting value
per component. Then $HM+M^\top H$ is positive diagonal.
The same $H$ works after sufficiently small positive strengths
are restored on all omitted links, including any reverse links.
The resident principal block remains invertible, and its solution
and the missing rates retain their strict signs by continuity.
The empty case $P=S=\varnothing$ works by taking all strengths
small. This completes the proof.
\end{proof}

\section{Richness and guaranteed species}

Let $U$ be the vertices with a directed path to $P$ in the full
map, including $P$ itself.

\begin{corollary}\label{range}
The attainable sets are closed under union and have maximum member
$U$. If the minimum attainable size is $m$, every integer from
$m$ to $|U|$ is attained. Any two attainable sets can be joined
by a sequence of attainable sets, changing one species at a time,
of length equal to the size of their symmetric difference.
\end{corollary}
\begin{proof}
The two conditions survive unions, and $U$ satisfies both.
For nested attainable sets $S\subset T$ add first any new members
of $P$, then the remaining species in order of increasing distance
to $P\cap T$ inside $T$. Every new member has the required path.
All previously suppressed species still missing retain a predator.
Apply this first to a minimum set and $U$, then to each of two
given sets and their union, reversing the second sequence.
\end{proof}

\begin{theorem}\label{switch}
If $S$ and $S\cup\{v\}$ are attainable, the two can be realized on
opposite sides of a threshold by changing the strength of just one
link incident to $v$. The change can be arbitrarily small if the
other strengths are chosen appropriately.
\end{theorem}
\begin{proof}
When $v\in P$ the larger set is automatically attainable by the
criterion. Realize $S$ strictly on the graph with $v$ deleted. This is possible
by Theorem~\ref{attain} since both conditions for the remaining
vertices still hold. If $b_v<0$, choose an arrow $v\to i$ with
$i\in S$, using the food path at the larger support. If $b_v>0$
choose $i\to v$ with $i\in S$, using suppression at the smaller one.
Start with all other links incident to $v$ at zero. Vary the chosen
strength $a$ across the positive value where
$b_v+e_{vi}a x_i=0$ in the first case or $b_v-a x_i=0$ in the second.
The old state remains an equilibrium with $v$ absent. Extend its
diagonal weight matrix by the weight at $v$ making this one link's
cross terms cancel. This preserves diagonal stability.

At threshold, the equilibrium equations on $S\cup\{v\}$ have exactly
the old solution with coordinate $v$ zero. On the side with positive
missing rate the augmented coordinate is strictly positive. Indeed it
equals the missing rate divided by the Schur complement of $M_{SS}$,
which is positive since principal determinants are positive. For the
latter fact interpolate the scaled principal matrix linearly from
the identity, preserving positive definite symmetric part throughout.
The other resident abundances and all remaining missing-species
inequalities stay strict by continuity. First choose two strengths arbitrarily close on opposite sides.
Then restore the other incident strengths at common positive values
small enough for both assignments. This leaves
the two strict supports intact and shifts the threshold continuously,
since at $v=0$ the old solution is independent of its incident strengths.
\end{proof}

Each step of Corollary~\ref{range} consequently has its own
one-link realization. The choices of the other strengths need not
agree between successive steps. These are comparisons between
saturated states at different parameters, distinct from transitions
in an invasion graph at fixed parameters \cite{HS}.

In the following deletion problem, growth signs are held fixed even
when a consumer loses all its prey.
\begin{theorem}\label{cut}
A species $v$ is present for every admissible assignment if and only
if $v\in P$ and no predator of $v$ reaches $P\setminus\{v\}$ in
the graph with $v$ deleted, allowing paths of length zero.
For $v\in P$, the minimum cost of
deleting links so that this universal presence holds is a minimum
directed cut, for arbitrary nonnegative finite link costs.
\end{theorem}
\begin{proof}
The support $P$ is attainable, ruling out a universal guarantee for
a species outside it. A missing $v\in P$ needs a resident predator
with a path as stated. Conversely if that path exists, take
$P\setminus\{v\}$ together with its vertices. Both conditions hold
and $v$ is missing.

Remove $v$ and replace each $i\to v$ by an edge from a new source
to $i$ of the same cost. Keep all links among remaining vertices
with their costs, and connect every other member of $P$ to a sink at
cost exceeding the sum of finite link costs. The source reaches the
sink precisely when the indicated predator path exists. Deleting a
link out of $v$ cannot affect the test. A minimum cut therefore
gives exactly the stated cost.
\end{proof}

The cut quantifies how many potential feeding routes prevent a
guarantee under complete uncertainty in strengths. It is not an
estimate of the effect of deleting links in an ecosystem. In
particular different species can have conflicting guarantees.

\section{Computational limits}

\begin{theorem}\label{minimum}
Deciding whether some attainable support has size at most $k$
is NP-complete, even for a two-level web with identical efficiencies,
unit damping, basal growth one and consumer growth minus one.
On an oriented forest the minimum is computable in linear time.
\end{theorem}
\begin{proof}
A support is a certificate verifiable by graph search. Reduce from
set cover on a nonempty universe $E$ with a family covering $E$.
Take a basal vertex per element and one extra basal vertex $a$.
A consumer per set eats that set's elements and $a$. Let the cover
number be $t$. A minimum cover together with $a$ gives an
attainable set of size $t+1$.

Suppose an attainable support contains a nonempty collection $C$ of
consumers. Every element outside the union of their sets must be
present, and at least one further basal vertex in their combined diet
must be present. The sets in $C$, together with one set per uncovered
element, form a cover. Hence the support has size at least $t+1$.
Without consumers all $|E|+1$ basal vertices must remain. This
proves the reduction.

On an oriented forest the first condition reduces to requiring each
resident outside $P$ to have a resident prey. Following such choices
must terminate in $P$. Root each component. At every vertex keep
minimum descendant costs for the four choices of presence bits of
the vertex and its parent. Charge one for its presence and combine
the child costs, remembering a single bit for whether a required
neighbour is already present. A present negative-growth vertex
needs a prey, a missing positive-growth vertex needs a predator,
and otherwise the bit can start satisfied. Initialize with the
parent's contribution and retain only satisfied final combinations.
Induction from the leaves gives the minimum and each edge requires
a bounded number of operations.
\end{proof}

\section{Using bounds on interaction strengths}

The constructions use strengths of unrestricted magnitude. In some
settings one can estimate an upper bound on attack rates without
knowing the full community matrix. The following test allows the
topological guarantee to be strengthened when such bounds are available.

\begin{proposition}\label{caps}
Suppose $0<e_{ij}\le1$ for all links, $v\in P$ and
$a_{iv}\le u_i$ for predators $i$ of $v$. Let $J$ consist of the
predators of $v$ that can reach another member of $P$ without $v$.
Put $b_i^+=\max(0,b_i)$ and
\[
 E_v=\sum_{j\ne v}\frac{(b_j^+)^2}{4d_j},\qquad
 R_v=\sum_{i\in J}\frac{u_i b_i^+}{2d_i}
         +\left(E_v\sum_{i\in J}\frac{u_i^2}{d_i}\right)^{1/2}.
\]
If $R_v<b_v$ then $v$ is present at every saturated state satisfying
the stated bounds and diagonal stability.
\end{proposition}
\begin{proof}
Suppose $v$ is missing. At any equilibrium summing the population
equations gives
\[
 \sum_i (d_i x_i^2-b_i x_i)=
 -\sum_{i\to j}(1-e_{ij})a_{ij}x_i x_j\le0.
\]
Replace each $b_i$ by $b_i^+$ and complete the squares, omitting $v$.
This gives $\sum_{i\ne v}d_i(x_i-b_i^+/(2d_i))^2\le E_v$.
By Theorem~\ref{attain} every present predator of $v$ belongs to $J$.
Cauchy--Schwarz bounds their total pressure by $R_v$. This would
give a strictly positive rate for $v$, contrary to saturation.
\end{proof}

One may restrict the sum in $E_v$ to the set reachable from $J$
after deleting $v$, including $J$ itself. This set contains every
remaining prey of its members. In its summed balance, predation
by outsiders adds only nonpositive terms. Completing squares on
this set therefore gives the same estimate with the restricted
budget. The test is sufficient only. Dropping the dissipated
fluxes and negative intrinsic rates may overestimate the pressure.

\section{An example and limitations}

A consumer with two basal foods gives minimum richness two. Either
food with the consumer suffices, as do both foods without the
consumer. No species is guaranteed. Removing one of its links
leaves both foods guaranteed for all remaining admissible strengths.
This example shows why counting individually guaranteed species
can underestimate minimum richness.

For example, take positive intrinsic growth one at the two basal
species, intrinsic growth $-1$ at the consumer and unit damping
everywhere. Assume efficiencies at most one. For either basal vertex
the other supplies $E_v=1/4$, so $R_v=u/2$ for an attack cap $u$
on the link to that vertex. A cap strictly below two guarantees
persistence of the corresponding food, even with the second link
still in place. For a sharper test, complete the square with the actual negative
consumer rate. At a missing food the consumer must satisfy
$x^2+x\le 1/4$ by the summed population equations. The improved
threshold is $2(1+\sqrt{2})$. At unit efficiency it is sharp.
Put the other food at $1/2$, the consumer at
$(\sqrt{2}-1)/2$ and set the feeding strength on that food to
the reciprocal of twice this consumer abundance. The food at zero
then has rate zero at the threshold. This example is shared with the
companion paper \cite{Q}, which gives exact thresholds on basal resources in forests
and a linear program for joint biomass targets.

In Theorem~\ref{attain} the strength range is open and unbounded. In the construction,
the pressure needed to suppress a missing positive-growth species may
require a very large coefficient. Empirical bounds on link strengths,
uncertainty about external resources and alternative functional
responses would change the problem. Treating every record with
no observed prey as a growing population, for instance, would
misrepresent many detrital resources. These distinctions matter
when using the criteria to design measurements.

\section*{Research disclosure}
This work is entirely AI-generated. No human authorship or understanding is claimed.
Josh Winters accepts responsibility for the deposit. Claude Opus 5.6 and Gemini Carbon reviewed a later draft.

OpenAI Codex developed the mathematical arguments and prepared this
manuscript. Claude Opus 5.6 and Fable 5.2 reviewed an earlier
draft and suggested retaining intrinsic losses in the cap estimate.
All proofs are analytic. There has been no independent
human verification.

\end{document}